\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow}
\usepackage{caption}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{positioning,calc}
\usepackage[
  colorlinks=true,
  linkcolor=blue!65!black,
  citecolor=blue!65!black,
  urlcolor=blue!65!black,
  pdftitle={Cubic Excess in Two Brouwer-Type Inequalities for Distance Matrices},
  pdfauthor={Aravind Kolumum Raja}
]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}

\title{\vspace{-2.0em}\bfseries Cubic Excess in Two Brouwer-Type Inequalities for Distance Matrices}

\author{Aravind Kolumum Raja\thanks{Companion verification artifacts (\texttt{Disproof.lean}, pure core Lean~4.36.0; \texttt{verify\_disproof.py}, pure Python standard library exact arithmetic) accompany this manuscript. Extensive AI assistance was used throughout this work; see the Disclosure of AI Use section.}\\
\small Recommendium Labs\\
\small \href{mailto:aravindkr@caa.columbia.edu}{\texttt{aravindkr@caa.columbia.edu}} \;/\; \href{mailto:aravind@recommendium.com}{\texttt{aravind@recommendium.com}}}
\date{December 29, 2026}

\begin{document}
\maketitle
\vspace{-1.2em}

\begin{abstract}
Brouwer conjectured that the sum of the $r$ largest Laplacian eigenvalues of an $m$-edge graph is at most $m + \binom{r+1}{2}$. By analogy, two cubic-correction distance inequalities have been studied: for the distance signless Laplacian $D^Q(G) = \Tr(G) + D(G)$ on connected non-path graphs $G \not\cong P_n$, Alhevaz, Baghipur, Ganie, and Pirzada (2021, Question~1) asked whether $\sum_{i=1}^r \rho_i^Q(G) \le W(G) + \binom{r+2}{3}$ ($2 \le r \le n$; they reported computer counterexamples at $r=3,4$ and proposed a different Conjecture~1, while Zhang, Wang, and Miao, 2026, later restated the cubic bound for $1 \le r \le n$); and for the distance Laplacian $D^L(G) = \Tr(G) - D(G)$, motivated by Zhou, Wang, and Chai (2025), Huang (2026) and Alali, Rani, Mir, and Nisar (2026) investigated $\sum_{i=1}^r \partial_i^L(G) \le W(G) + \binom{r+2}{3}$ ($1 \le r \le n$), where $W(G)$ is the Wiener index.

We analyze both cubic inequalities uniformly across the entire one-parameter family $M_\beta(G) = \Tr(G) + \beta D(G)$ ($\beta \in \R$) via an elementary Schur--Horn transmission-sum obstruction: for every $r$-subset $S \subseteq V(G)$, the sum $S_r(M_\beta(G))$ of the $r$ largest eigenvalues satisfies $S_r(M_\beta(G)) - W(G) \ge W_G(S) - W_G(V \setminus S)$ and $0 \le S_r(M_\beta(G)) - T_r(G) \le |\beta| n^{5/2}$. At $r = \lfloor 2n/3 \rfloor$, paths $P_n$ ($n \ge 9$), non-path broom trees $B(2, n-2)$ ($n \ge 10$), and unicyclic lollipops $K_3 \cdot P_{n-3}$ ($n \ge 10$) violate the cubic bound for every $\beta \in \R$ with excess $\frac{5}{162}n^3 + O_\beta(n^2)$. More generally, for any fixed rooted connected graph $H$, fixed $\beta \in \R$, and fixed $x \in (\sqrt{6}-2, 1)$, the tail-glued graph $G_n = H \cdot P_{n-h}$ has cubic excess $\frac{(1-x)(x^2+4x-2)}{12} n^3 + O_{H,\beta}(n^{5/2})$ at $r_n = \lfloor x n \rfloor$, attaining the limiting maximum excess $\frac{3\sqrt{3}-5}{6} n^3$ at $x^* = \sqrt{3}-1$ and limiting ratio ceiling $1 + \frac{1}{\sqrt{2}}$ at $x^{**} = 2-\sqrt{2}$ (independently obtained for $D^L$ on paths and trees in the earlier preprint of Eriksson, Dec.~1, 2026). None of these families contradict the actual Conjecture~1 of Alhevaz et al.\ (2021).

We further provide: (i)~an exhaustive exact-arithmetic census for $n \le 6$ identifying all six minimal non-path $D^Q$ violators at $n = 6$, each certified by an exact orthogonal-integer Ky Fan witness; (ii)~a complete refutation of Theorems~3.2 and~5.6 of Alali, Rani, Mir, and Nisar (\emph{AIMS Math.}, 2026) on uniform caterpillars of diameter at least~$6$ under both corona and internal-spine subfamilies, together with a proof of the exact cutoff $s \ge 10$ for the corona combs $P_s \circ K_1$; (iii)~a fixed-diameter mid-clique path family $G_{L,q}$ of diameter $D = 2L$ and order $n = (\frac{1}{2} - o(1)) D^{4/3}$ violating the cubic bound for every $\beta \in \R$, paired with an unconditional fixed-$\beta$ upper threshold $n = O_\beta(D^{3/2})$ narrowing the fixed-$\beta$ sufficiency exponent unconditionally to $[4/3, 3/2]$; and (iv)~an analysis of $2$-connected graphs motivating a repaired conjecture. Core lower bounds, infinite-family refutations, and twelve finite exact certificates are verified in pure core Lean~4.36.0 with zero external libraries, zero \texttt{sorry}, and zero \texttt{native\_decide}.
\end{abstract}


\section{Introduction}

Let $G = (V, E)$ be a finite, simple, undirected, connected graph of order $n = |V|$. For $u, v \in V$, let $d_G(u, v)$ denote the shortest-path distance between $u$ and $v$, let $D(G) = (d_G(u, v))_{u, v \in V}$ be the distance matrix, and let
\[
  \Tr_G(v) := \sum_{u \in V} d_G(v, u),
  \qquad
  W(G) := \sum_{\{u, v\} \subseteq V} d_G(u, v) = \frac{1}{2} \sum_{v \in V} \Tr_G(v)
\]
denote the \emph{transmission} of vertex $v$ and the \emph{Wiener index} of $G$, respectively. Writing $\Tr(G) := \diag(\Tr_G(v) : v \in V)$, Aouchiche and Hansen~\cite{AH2013} introduced the \emph{distance Laplacian matrix} and the \emph{distance signless Laplacian matrix} (see also the survey~\cite{AH2014})
\[
  D^L(G) := \Tr(G) - D(G),
  \qquad
  D^Q(G) := \Tr(G) + D(G),
\]
both of which are real symmetric positive semidefinite matrices whose trace equals $2 W(G)$. We denote their eigenvalues in non-increasing order by
\[
  \partial_1^L(G) \ge \partial_2^L(G) \ge \cdots \ge \partial_n^L(G) = 0,
  \qquad
  \rho_1^Q(G) \ge \rho_2^Q(G) \ge \cdots \ge \rho_n^Q(G) \ge 0,
\]
and set $U_r(G) := \sum_{i=1}^r \partial_i^L(G)$ and $M_r^Q(G) := \sum_{i=1}^r \rho_i^Q(G)$ for $1 \le r \le n$ (with $U_0(G) = M_0^Q(G) = 0$).

Motivated by Brouwer's classical conjecture~\cite{BH2012} for the ordinary graph Laplacian, namely $\sum_{i=1}^r \mu_i(G) \le |E(G)| + \binom{r+1}{2}$ (for which a recent proof has been announced in the preprint of Kothari and Tudose~\cite{KothariTudose2026}), two cubic-correction analogues for distance matrices have been investigated in the literature:
\begin{equation}\label{eq:DQ-ineq}
  M_r^Q(G) = \sum_{i=1}^r \rho_i^Q(G) \;\le\; W(G) + \binom{r+2}{3},
\end{equation}
\begin{equation}\label{eq:DL-ineq}
  U_r(G) = \sum_{i=1}^r \partial_i^L(G) \;\le\; W(G) + \binom{r+2}{3}.
\end{equation}
Here the combinatorial term $\binom{r+2}{3} = \frac{r(r+1)(r+2)}{6}$ equals the Wiener index of the path $P_{r+1}$, so~\eqref{eq:DQ-ineq} and~\eqref{eq:DL-ineq} hold automatically at $r = n$ since $U_n(G) = M_n^Q(G) = 2 W(G) \le W(G) + \binom{n+1}{3} < W(G) + \binom{n+2}{3}$.

Careful attention to the primary sources is essential for both inequalities:
\begin{itemize}
  \item \textbf{Distance signless Laplacian~\eqref{eq:DQ-ineq}.} Alhevaz, Baghipur, Ganie, and Pirzada~\cite{ABGP2021} verified~\eqref{eq:DQ-ineq} for graphs of diameter~$1$ and~$2$, threshold graphs, and diameter-$2$ split graphs, observed that paths violate~\eqref{eq:DQ-ineq}, and posed~\eqref{eq:DQ-ineq} for connected non-path graphs $G \not\cong P_n$ and $2 \le r \le n$ as \emph{Question~1}. In Section~4 of~\cite{ABGP2021}, the authors already reported computer-found counterexamples to Question~1 at $r = 3, 4$, and subsequently proposed a \emph{different} conjecture (\emph{Conjecture~1} of~\cite{ABGP2021}):
  \begin{equation}\label{eq:ABGP-conj1}
    M_r^Q(G) \;\le\; W(G) + \binom{r+1}{2}\!\left(n - \frac{2r+1}{3}\right)
    \qquad (1 \le r \le n),
  \end{equation}
  for all connected graphs $G$. Subsequently, Zhang, Wang, and Miao~\cite{ZWM2026} restated the cubic inequality~\eqref{eq:DQ-ineq} in their abstract for $1 \le r \le n$ (and studied graphs of diameter~$3$ and~$4$), and Mushtaq, Pirzada, and Khan~\cite[Problem~1]{MPK2026} cited the $2 \le r \le n$ formulation. As we verify in Sections~\ref{sec:infinite} and~\ref{sec:minimal}, our counterexamples refute~\eqref{eq:DQ-ineq} (ABGP Question~1 and the cubic formulation of~\cite{ZWM2026}), whereas they satisfy~\eqref{eq:ABGP-conj1} by a wide margin.
  \item \textbf{Distance Laplacian~\eqref{eq:DL-ineq}.} Motivated by the problem introduced by Zhou, Wang, and Chai~\cite{ZWC2025}, the subsequent literature uses two slightly different formulations: Mushtaq, Pirzada, and Khan~\cite[pp.~193--194]{MPK2026} formulate~\eqref{eq:DL-ineq} for $2 \le r \le n$ as a classification problem (and establish sufficient conditions for specific diameter-$3$ and diameter-$4$ families at large orders), whereas Huang~\cite[eq.~(2.5)]{Huang2026} and Alali, Rani, Mir, and Nisar~\cite{ARMN2026} study~\eqref{eq:DL-ineq} as a universal inequality for all connected graphs and $1 \le r \le n$. In particular, Huang~\cite{Huang2026} proved~\eqref{eq:DL-ineq} for all diameter-$2$ graphs except $K_{1,3}$ ($r=2$) and $K_{1,4}$ ($r=3$), for all graphs of maximum degree $\Delta = n - k$ ($k \ge 2$) once $n \ge \max\{10, \lceil 5(k-1)^{3/2}\rceil\}$, and for all graphs of diameter at most $D \ge 2$ once $n \ge \lceil \frac{4}{9}(D+1)^3 \rceil$. Alali, Rani, Mir, and Nisar~\cite{ARMN2026} claimed to prove~\eqref{eq:DL-ineq} for all uniform caterpillars of diameter at least~$6$ alongside a linear spectral radius bound $\partial_1^L \le 2.2 n$. Every distance-Laplacian counterexample in the present paper uses rank $r \ge 2$ and therefore applies under both rank ranges $1 \le r \le n$ and $2 \le r \le n$.
  \item \textbf{Prior preprint overlap and scope of this paper.} While revising this work, we became aware of the earlier public preprint of Eriksson~\cite{Eriksson2026} (December~1, 2026; screened without peer review), which independently established the refutation of~\eqref{eq:DL-ineq} on paths and non-path trees, the optimal path-limit constants $\frac{3\sqrt{3}-5}{6}$ and $1 + \frac{1}{\sqrt{2}}$ (at $x^* = \sqrt{3}-1$ and $x^{**} = 2-\sqrt{2}$), the $D^{4/3}$ fixed-diameter lower-bound exponent with leading constant $1/2$ (via a clique \emph{attached} to the midpoint of a path), and a conditional upper threshold $\lceil 2D^{3/2}/\sqrt{3}\rceil + 3D$ for $D^L$ assuming the ordinary Laplacian bound of~\cite{KothariTudose2026}.

  The present paper complements~\cite{Eriksson2026} with six distinct contributions: (1)~a uniform treatment of the full one-parameter family $M_\beta(G) = \Tr(G) + \beta D(G)$ ($\beta \in \R$), covering~\eqref{eq:DQ-ineq} and~\eqref{eq:DL-ineq} simultaneously; (2)~an \emph{unconditional} fixed-$\beta$ upper sufficiency threshold $n = O_\beta(D^{3/2})$ (Theorem~\ref{thm:D32-upper}) that requires no ordinary Laplacian input and applies equally to $D^Q$, paired with our distinct midpoint-replacement construction $G_{L,q}$; (3)~arbitrary fixed rooted attachments $H \cdot P_{n-h}$ with uniform grid convergence and explicit all-$n$ ($n \ge 9, 10$) edge-cut error bounds; (4)~an exhaustive exact-arithmetic small-order census ($n \le 6$) certifying all six minimal non-path $D^Q$ violators via exact orthogonal-integer witnesses; (5)~a complete refutation of Theorems~3.2 and~5.6 of~\cite{ARMN2026} on uniform caterpillars under both corona and internal-spine subfamilies, together with a proof of the exact cutoff $s \ge 10$ for $P_s \circ K_1$ (Proposition~\ref{prop:comb-cutoff}); and (6)~a zero-dependency pure core Lean~4.36.0 formalization of all core lower bounds, infinite-family refutations, and twelve finite certificates, alongside an investigation of $2$-connected graphs.
\end{itemize}

\section{The Universal Schur--Horn Transmission-Sum Obstruction}

For any real parameter $\beta \in \R$, consider the symmetric generalized distance matrix
\[
  M_\beta(G) := \Tr(G) + \beta D(G),
\]
which specializes to $D^L(G)$ at $\beta = -1$, to $D^Q(G)$ at $\beta = +1$, and to the diagonal transmission matrix $\Tr(G)$ at $\beta = 0$. Let $\lambda_1(M_\beta(G)) \ge \cdots \ge \lambda_n(M_\beta(G))$ be the eigenvalues of $M_\beta(G)$, let $S_r(M_\beta(G)) := \sum_{i=1}^r \lambda_i(M_\beta(G))$ (with $S_0 := 0$), and let
\[
  T_r(G) := \max_{\substack{S \subseteq V(G) \\ |S| = r}} \sum_{v \in S} \Tr_G(v)
\]
denote the sum of the $r$ largest vertex transmissions of $G$. For any subset $X \subseteq V(G)$, define its internal distance sum $W_G(X) := \sum_{\{u, v\} \subseteq X} d_G(u, v)$ (measured in the ambient graph $G$).

\begin{theorem}[Universal Schur--Horn Obstruction and $\beta$-Independence]\label{thm:schur-horn}
Let $G$ be a connected graph of order $n \ge 1$, let $\beta \in \R$, and let $1 \le r \le n$.
\begin{enumerate}
  \item[\emph{(i)}] For every $r$-subset $S \subseteq V(G)$,
  \begin{equation}\label{eq:SH-identity}
    S_r(M_\beta(G)) - W(G)
    \;\ge\; \sum_{v \in S} \Tr_G(v) - W(G)
    \;=\; W(G) - \sum_{v \notin S} \Tr_G(v)
    \;=\; W_G(S) - W_G(V \setminus S).
  \end{equation}
  In particular, $S_r(M_\beta(G)) \ge T_r(G)$ for every $\beta \in \R$.
  \item[\emph{(ii)}] Conversely, the partial spectral sum is concentrated around $T_r(G)$ up to $O_\beta(n^{5/2})$:
  \begin{equation}\label{eq:beta-concentration}
    0 \;\le\; S_r(M_\beta(G)) - T_r(G)
    \;\le\; |\beta| \sqrt{r}\, \|D(G)\|_F
    \;\le\; |\beta|\, n^{5/2},
  \end{equation}
  where the final inequality is strict whenever $\beta \neq 0$ and $n \ge 2$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Since the diagonal entries of $M_\beta(G)$ are precisely $\Tr_G(v)$ ($v \in V$) independently of $\beta$, Ky Fan's variational principle applied to the $r$ orthonormal standard basis vectors $\{e_v : v \in S\}$ (equivalently, the Schur--Horn majorization theorem) yields $S_r(M_\beta(G)) \ge \sum_{v \in S} e_v^\top M_\beta(G) e_v = \sum_{v \in S} \Tr_G(v)$. Writing $W_G(S, \bar{S}) := \sum_{u \in S,\, v \notin S} d_G(u, v)$ with $\bar{S} = V \setminus S$, we have
\[
  \sum_{v \in S} \Tr_G(v) = 2 W_G(S) + W_G(S, \bar{S}),
  \qquad
  W(G) = W_G(S) + W_G(S, \bar{S}) + W_G(\bar{S}).
\]
Subtracting the second identity from the first cancels the cross-cut term $W_G(S, \bar{S})$ identically and gives $\sum_{v \in S} \Tr_G(v) - W(G) = W_G(S) - W_G(\bar{S})$. Since $\sum_{v \in V} \Tr_G(v) = 2 W(G)$, this also equals $W(G) - \sum_{v \notin S} \Tr_G(v)$.

(ii) The lower bound $S_r(M_\beta(G)) \ge T_r(G)$ is immediate from~(i). For the upper bound, Ky Fan's subadditivity theorem~\cite{HJ2013} applied to $M_\beta(G) = \Tr(G) + \beta D(G)$ yields
\[
  S_r(M_\beta(G)) \;\le\; S_r(\Tr(G)) + S_r(\beta D(G))
  \;=\; T_r(G) + \sum_{i=1}^r \lambda_i(\beta D(G)).
\]
By the Cauchy--Schwarz inequality,
\[
  \sum_{i=1}^r \lambda_i(\beta D(G))
  \;\le\; \sqrt{r} \left(\sum_{i=1}^n \lambda_i(\beta D(G))^2\right)^{1/2}
  \;=\; |\beta| \sqrt{r}\, \|D(G)\|_F.
\]
Since $d_G(u, v) \le n - 1$ for all $u \neq v$ and $d_G(v, v) = 0$, we have $\|D(G)\|_F^2 = \sum_{u \neq v} d_G(u, v)^2 \le n(n-1)(n-1)^2 = n(n-1)^3 < n^4$ for all $n \ge 1$ (with equality in the first bound for $K_1$ and $K_2$). Thus $\|D(G)\|_F < n^2$, and since $r \le n$ we obtain $|\beta|\sqrt{r}\,\|D(G)\|_F \le |\beta| n^{5/2}$, strictly when $\beta \neq 0$ and $n \ge 2$.
\end{proof}

\begin{remark}
Theorem~\ref{thm:schur-horn}(ii) shows that for any fixed $\beta \in \R$ and any sequence of graphs $G_n$, the normalized partial spectral sum $n^{-3} S_r(M_\beta(G_n))$ agrees uniformly across all ranks $1 \le r \le n$ with $n^{-3} T_r(G_n)$ up to $O_\beta(n^{-1/2})$. In particular,~\eqref{eq:DQ-ineq} and~\eqref{eq:DL-ineq} share the exact same $\Theta(n^3)$ obstruction landscape.
\end{remark}

\section{Infinite Cubic-Growth Counterexample Families}\label{sec:infinite}

We now apply Theorem~\ref{thm:schur-horn}(i) to three explicit infinite families---paths $P_n$, non-path broom trees $B(2, n-2)$, and unicyclic lollipops $K_3 \cdot P_{n-3}$---and then extend the asymptotic limits to arbitrary fixed rooted attachments $H \cdot P_{n-h}$.

For $n \ge 4$, label the vertex set as $\{0, 1, \dots, n-1\}$ and define:
\begin{itemize}
  \item the \emph{path} $P_n$ with edges $\{i, i+1\}$ ($0 \le i \le n-2$);
  \item the \emph{broom tree} $B(2, n-2)$ obtained from the path $0 - 1 - \cdots - (n-2)$ by attaching a pendant leaf $\{1, n-1\}$ (so $\deg(1) = 3$ and $B(2, n-2) \not\cong P_n$);
  \item the \emph{unicyclic lollipop} $K_3 \cdot P_{n-3}$ obtained from $B(2, n-2)$ by adding the chord $\{0, n-1\}$ (forming the triangle $0 - 1 - (n-1) - 0$, so $K_3 \cdot P_{n-3}$ is neither a path nor a tree).
\end{itemize}

\begin{lemma}[Exact Transmissions and Wiener Indices]\label{lem:exact-tr}
For every $n \ge 4$:
\begin{enumerate}
  \item[\emph{(a)}] In $P_n$, $W(P_n) = \frac{(n-1)n(n+1)}{6}$ and $\Tr_{P_n}(i) = \frac{i(i+1)}{2} + \frac{(n-1-i)(n-i)}{2}$ for $0 \le i \le n-1$.
  \item[\emph{(b)}] In $B(2, n-2)$,
  \[
    W(B(2, n-2)) = \frac{(n-2)(n-1)n}{6} + \frac{(n-2)(n-1)}{2} + 2,
  \]
  $\Tr_B(0) = \Tr_B(n-1) = \frac{(n-2)(n-1)}{2} + 2$, and for $1 \le i \le n-2$,
  \[
    \Tr_B(i) = \frac{i(i+1)}{2} + \frac{(n-2-i)(n-1-i)}{2} + i = i^2 - (n-3)i + \binom{n-1}{2}.
  \]
  \item[\emph{(c)}] Adding the chord $\{0, n-1\}$ changes only $d(0, n-1)$ from $2$ to $1$. Hence in $K_3 \cdot P_{n-3}$,
  \[
    W(K_3 \cdot P_{n-3}) = W(B(2, n-2)) - 1,
    \qquad
    \Tr_L(i) = \begin{cases} \Tr_B(i) - 1 & \text{if } i \in \{0, n-1\}, \\ \Tr_B(i) & \text{if } 1 \le i \le n-2. \end{cases}
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(a) is standard. For~(b), vertices $\{0, 1, \dots, n-2\}$ induce $P_{n-1}$ isometrically, while the leaf $n-1$ has distance $2$ to vertex $0$ and distance $i$ to vertex $i$ for $1 \le i \le n-2$. Summing gives $\Tr_B(n-1) = 2 + \sum_{i=1}^{n-2} i = 2 + \binom{n-1}{2}$, $\Tr_B(0) = \Tr_{P_{n-1}}(0) + 2$, and $\Tr_B(i) = \Tr_{P_{n-1}}(i) + i = i^2 - (n-3)i + \binom{n-1}{2}$ for $1 \le i \le n-2$; summing half the transmissions yields $W(B(2, n-2)) = W(P_{n-1}) + \Tr_B(n-1)$. For~(c), the chord $\{0, n-1\}$ shortens no path to any vertex $1 \le i \le n-2$ because $d_B(0, i) = d_B(n-1, i) = i$; it only decreases $d(0, n-1)$ from $2$ to $1$.
\end{proof}

\begin{theorem}[All-$n$ Simultaneous Violations of~\eqref{eq:DQ-ineq} and~\eqref{eq:DL-ineq}]\label{thm:all-n}
Let $\beta \in \R$ be arbitrary and set $r = \lfloor 2n/3 \rfloor$.
\begin{enumerate}
  \item[\emph{(i)}] For every integer $n \ge 9$, the path $P_n$ satisfies
  \[
    S_r(M_\beta(P_n)) \;\ge\; T_r(P_n) \;>\; W(P_n) + \binom{r+2}{3}.
  \]
  \item[\emph{(ii)}] For every integer $n \ge 10$, both the non-path tree $B(2, n-2)$ and the non-tree unicyclic lollipop $K_3 \cdot P_{n-3}$ satisfy
  \[
    S_r(M_\beta(G)) \;\ge\; T_r(G) \;>\; W(G) + \binom{r+2}{3}.
  \]
\end{enumerate}
In all three families, the spectral excess satisfies
\[
  S_r(M_\beta(G)) - W(G) - \binom{r+2}{3} \;=\; \frac{5}{162} n^3 + O_\beta(n^2).
\]
In particular,~\eqref{eq:DL-ineq} fails for every $n \ge 9$ on paths and for every $n \ge 10$ on both non-path trees and unicyclic graphs, and~\eqref{eq:DQ-ineq} fails for every $n \ge 10$ on both non-path trees and unicyclic graphs (all with $r \ge 6$).
\end{theorem}

\begin{proof}
Set $m = n - r$. For $G \in \{B(2, n-2), K_3 \cdot P_{n-3}\}$ and $n \ge 10$, choose the omitted window $M = \{a, a+1, \dots, a+m-1\}$ with $a = \lfloor (r-1)/2 \rfloor$, and let $S = V \setminus M$. Since $n \ge 10$ implies $r \ge 6$, we have $a \ge 2$ and $a + m - 1 = n - 1 - \lceil (r+1)/2 \rceil \le n - 5 < n - 3$, so $M \subseteq \{1, \dots, n-3\}$. By Theorem~\ref{thm:schur-horn}(i) and Lemma~\ref{lem:exact-tr}(c),
\[
  \Delta_L(n) := \sum_{v \in S} \Tr_L(v) - W(K_3 \cdot P_{n-3}) - \binom{r+2}{3}
  = W(K_3 \cdot P_{n-3}) - \sum_{i=a}^{a+m-1} \Tr_B(i) - \binom{r+2}{3},
\]
and the corresponding quantity for $B(2, n-2)$ satisfies $\Delta_B(n) = \Delta_L(n) + 1$. Using $\sum_{i=0}^{t-1} i(i+1) = \frac{(t-1)t(t+1)}{3}$ and $\sum_{i=a}^{a+m-1} 2i = m(2a + m - 1)$, evaluating $6 \Delta_L(n)$ on the six residue classes $n = 6k + s$ ($s \in \{0, \dots, 5\}$) produces the exact cubics:
\begin{align*}
  6 \Delta_L(6k + 0) &= 40k^3 - 48k^2 - 34k + 12 && (k \ge 2 \iff n \ge 12), \\
  6 \Delta_L(6k + 1) &= 40k^3 - 36k^2 - 40k + 12 && (k \ge 2 \iff n \ge 13), \\
  6 \Delta_L(6k + 2) &= 40k^3 - 12k^2 - 52k      && (k \ge 2 \iff n \ge 14), \\
  6 \Delta_L(6k + 3) &= 40k^3 + 12k^2 - 52k - 12 && (k \ge 2 \iff n \ge 15), \\
  6 \Delta_L(6k + 4) &= 40k^3 + 24k^2 - 46k - 12 && (k \ge 1 \iff n \ge 10), \\
  6 \Delta_L(6k + 5) &= 40k^3 + 48k^2 - 34k - 24 && (k \ge 1 \iff n \ge 11).
\end{align*}
Shifting $k = t + 2$ for $s \in \{0, 1, 2, 3\}$ and $k = t + 1$ for $s \in \{4, 5\}$ makes every polynomial coefficient of $t \ge 0$ strictly positive (for instance, $6\Delta_L(6(t+2)) = 40t^3 + 192t^2 + 254t + 72 > 0$). Thus $\Delta_B(n) > \Delta_L(n) \ge 1$ for all $n \ge 10$, with $\Delta_L(n) = \frac{40}{6 \cdot 6^3} n^3 + O(n^2) = \frac{5}{162} n^3 + O(n^2)$.

For part~(i), the same calculation for $P_n$ with $a_P = \lfloor r/2 \rfloor$ yields $6\Delta_P(6k+s) = 40k^3 + c_2(s)k^2 + c_1(s)k + c_0(s)$ with $(c_2, c_1, c_0)$ equal to $(-48,-10,0)$, $(-36,-16,0)$, $(-12,-28,-6)$ for $s=0,1,2$ ($k \ge 2$) and $(12,-28,-12)$, $(24,-22,-12)$, $(48,-10,-18)$ for $s=3,4,5$ ($k \ge 1$), all strictly positive for $n \ge 9$.

To upgrade the $O_\beta(n^{5/2})$ spectral error in~\eqref{eq:beta-concentration} to $O_\beta(n^2)$ for these three families, first note that the omitted window $M$ actually achieves $T_r(G)$: for $B(2, n-2)$ and $K_3 \cdot P_{n-3}$, the twins $\{0, n-1\}$ satisfy $\Tr_G(0) = \Tr_G(n-1) \ge \binom{n-1}{2} + 1$ and $\Tr_G(n-2) = \binom{n-1}{2} + n - 2 > \binom{n-1}{2}$, whereas on $\{1, \dots, n-3\}$ the parabola $\Tr_G(i) = i^2 - (n-3)i + \binom{n-1}{2} \le \binom{n-1}{2}$ is symmetric about $(n-3)/2$, and $a + (a+m-1) \in \{n-3, n-2\}$ ensures that $M$ selects $m$ vertices of minimum transmission (up to a boundary tie when $r$ is odd). The analogous symmetry holds for $P_n$. Second, the distance matrix of any tree $T$ decomposes as $D(T) = \sum_{e \in E(T)} C_e$, where $C_e$ is the bipartite cut matrix between the two components of $T - e$ (of sizes $a_e$ and $n - a_e$). Since $C_e$ has eigenvalues $\pm\sqrt{a_e(n - a_e)}$ and $n - 2$ zeros, Ky Fan subadditivity gives
\[
  0 \;\le\; S_r(M_\beta(T)) - T_r(T) \;\le\; S_r(\beta D(T))
  \;\le\; |\beta| \sum_{e \in E(T)} \sqrt{a_e(n - a_e)}
  \;\le\; |\beta| \frac{n(n-1)}{2}
\]
uniformly in $r$. For $K_3 \cdot P_{n-3}$, $D(K_3 \cdot P_{n-3}) = D(B(2,n-2)) - E_{0, n-1}$ where $E_{0, n-1}$ has eigenvalues $\pm 1$, adding at most $|\beta|$. Combining this with $T_r(G) - W(G) - \binom{r+2}{3} = \frac{5}{162} n^3 + O(n^2)$ establishes the $O_\beta(n^2)$ error bound.
\end{proof}

The same cubic obstruction persists when an \emph{arbitrary} fixed connected graph $H$ (with arbitrarily large clique number, chromatic number, cyclomatic number, or genus) is glued to one endpoint of a long path, and yields the sharp path-tail asymptotic ceilings.

\begin{theorem}[Arbitrary Tail-Glued Families and Asymptotic Ceilings]\label{thm:asymptotics}
Fix any connected graph $H$ on $h \ge 1$ vertices with a root $v_0 \in V(H)$, and for $n > h$ let $G_n = H \cdot P_{n-h}$ be obtained by identifying $v_0$ with one endpoint of $P_{n-h+1}$. Fix $\beta \in \R$.
\begin{enumerate}
  \item[\emph{(i)}] Uniformly over all $1 \le r \le n$, writing $x = r/n$,
  \begin{equation}\label{eq:uniform-grid}
    \frac{S_r(M_\beta(G_n)) - W(G_n)}{n^3}
    \;=\; \frac{x^3 - 3x^2 + 6x - 2}{12} + O_{H,\beta}(n^{-1/2}).
  \end{equation}
  In particular, for every fixed $x \in (0, 1)$, setting $r_n = \lfloor x n \rfloor$ (with $r_n \ge 1$ for $n \ge 1/x$),
  \begin{equation}\label{eq:exact-cubic-limit}
    \lim_{n\to\infty} \frac{S_{r_n}(M_\beta(G_n)) - W(G_n) - \binom{r_n + 2}{3}}{n^3}
    \;=\; E(x) := \frac{(1 - x)(x^2 + 4x - 2)}{12},
  \end{equation}
  which is strictly positive whenever $x \in (\sqrt{6} - 2, 1) \approx (0.4495, 1)$ (giving limiting violating-rank density $3 - \sqrt{6} \approx 55.05\%$).
  \item[\emph{(ii)}] The limiting maximum normalized cubic excess is attained uniquely at $x^* = \sqrt{3} - 1 \approx 0.7321$:
  \[
    \lim_{n\to\infty} \frac{1}{n^3} \max_{1 \le r \le n} \!\left(S_r(M_\beta(G_n)) - W(G_n) - \binom{r+2}{3}\right)
    \;=\; \frac{3\sqrt{3} - 5}{6} \approx 0.032692.
  \]
  \item[\emph{(iii)}] The limiting ratio ceiling is attained uniquely at $x^{**} = 2 - \sqrt{2} \approx 0.5858$:
  \[
    \lim_{n\to\infty} \max_{1 \le r \le n} \frac{S_r(M_\beta(G_n)) - W(G_n)}{\binom{r+2}{3}}
    \;=\; 1 + \frac{1}{\sqrt{2}} \approx 1.707107.
  \]
  Taking any non-path $H$ (for instance $H = K_3$) ensures $G_n \not\cong P_n$, so no constant replacement $W(G) + c\binom{r+2}{3}$ with $c < 1 + \frac{1}{\sqrt{2}}$ can hold for either $D^L(G)$ or $D^Q(G)$ on connected non-path graphs.
\end{enumerate}
\end{theorem}

\begin{proof}
Identify the $n - h + 1$ path vertices of $G_n = H \cdot P_{n-h}$ with $\{0, 1, \dots, n-h\}$ of $P_n$ (with $v_0$ at $n-h$) and map the remaining $h - 1$ vertices of $H \setminus \{v_0\}$ arbitrarily to $\{n-h+1, \dots, n-1\}$. Distances between any two vertices in $\{0, \dots, n-h\}$ are identical in $G_n$ and $P_n$, while at most $(h - 1)n$ unordered vertex pairs involve the remaining $h - 1$ vertices, each with distance in $[0, n]$. Hence $\|\Tr(G_n) - \Tr(P_n)\|_1 = O_H(n^2)$, which controls every top-$r$ sum uniformly:
\[
  |T_r(G_n) - T_r(P_n)| \;\le\; \|\Tr(G_n) - \Tr(P_n)\|_1 \;=\; O_H(n^2),
  \qquad
  |W(G_n) - W(P_n)| \;=\; O_H(n^2).
\]
In $P_n$, $\Tr_{P_n}(j) = \frac{j(j+1)+(n-1-j)(n-j)}{2} = n^2\big(\frac{1}{4} + (\frac{j}{n} - \frac{1}{2})^2\big) + O(n)$ uniformly in $j$, so the $n - r$ vertices of smallest transmission form a centered interval of length $n - r$ with Riemann-sum error $O(n^2)$ uniformly in $1 \le r \le n$. Putting $x = r/n$ and $y = 1 - x$, we obtain uniformly in $r$:
\begin{align*}
  \frac{T_r(P_n) - W(P_n)}{n^3}
  &= \frac{1}{6} - \int_{-y/2}^{y/2} \!\left(\frac{1}{4} + s^2\right) ds + O(n^{-1}) \\
  &= \frac{2 - 3y - y^3}{12} + O(n^{-1})
   = \frac{x^3 - 3x^2 + 6x - 2}{12} + O(n^{-1}).
\end{align*}
Combining this with the $\ell^1$ perturbation bound and Theorem~\ref{thm:schur-horn}(ii) ($O_\beta(n^{5/2})$ divided by $n^3$) yields~\eqref{eq:uniform-grid} uniformly over $1 \le r \le n$.

Subtracting $n^{-3}\binom{r+2}{3} = \frac{x^3}{6} + O(n^{-1})$ from~\eqref{eq:uniform-grid} gives
\[
  \frac{S_r(M_\beta(G_n)) - W(G_n) - \binom{r+2}{3}}{n^3}
  \;=\; E(x) + O_{H,\beta}(n^{-1/2})
\]
uniformly in $r$, which implies~\eqref{eq:exact-cubic-limit} and~(i). Since $E'(x) = \frac{2 - 2x - x^2}{4}$ has unique root $x^* = \sqrt{3} - 1$ on $(0, 1)$ with $E(x^*) = \frac{3\sqrt{3}-5}{6}$, uniform convergence on the grid $\{r/n : 1 \le r \le n\}$ yields~(ii).

For~(iii), observe that $p(x) := \frac{x^3 - 3x^2 + 6x - 2}{12}$ is strictly increasing on $[0, 1/4]$ (as $p'(x) = \frac{(x-1)^2+1}{4} > 0$) with $p(1/4) = -\frac{43}{768} < 0$. By~\eqref{eq:uniform-grid}, for all sufficiently large $n$ every rank $1 \le r \le n/4$ has $S_r(M_\beta(G_n)) - W(G_n) < 0$ and cannot achieve the positive maximum ratio. On $[1/4, 1]$, the normalized denominator $n^{-3}\binom{r+2}{3} = \frac{x^3}{6} + O(n^{-1})$ is uniformly bounded below by $\frac{1}{384} > 0$, so the ratio converges uniformly on $[1/4, 1]$ to
\[
  R(x) := \frac{x^3 - 3x^2 + 6x - 2}{2 x^3} = \frac{1}{2} - \frac{3}{2}z + 3z^2 - z^3
  \qquad (z = 1/x \in [1, 4]).
\]
Its derivative $-\frac{3}{2} + 6z - 3z^2 = 0$ has unique root $z^* = 1 + \frac{1}{\sqrt{2}} \in [1, 4]$, corresponding to $x^{**} = 1/z^* = 2 - \sqrt{2}$, where $R(x^{**}) = z^* = 1 + \frac{1}{\sqrt{2}}$.
\end{proof}

\begin{remark}[Compatibility with ABGP Conjecture~1~\eqref{eq:ABGP-conj1}]
Against the actual Conjecture~1 of~\cite{ABGP2021}, namely $W(G) + \binom{r+1}{2}(n - \frac{2r+1}{3})$, the normalized correction term is $\frac{x^2}{2}(1 - \frac{2x}{3}) = \frac{3x^2 - 2x^3}{6}$, so the limiting cubic excess of $H \cdot P_{n-h}$ against~\eqref{eq:ABGP-conj1} is
\[
  \frac{x^3 - 3x^2 + 6x - 2}{12} - \frac{3x^2 - 2x^3}{6}
  \;=\; \frac{(x - 1)(5x^2 - 4x + 2)}{12} \;<\; 0
  \qquad \forall\, x \in (0, 1).
\]
Thus tail-glued families pose no obstruction to~\eqref{eq:ABGP-conj1}.
\end{remark}

\section{Small-Order Census and Exact Certificates}\label{sec:minimal}

To determine the exact minimum orders of violators of~\eqref{eq:DQ-ineq} and~\eqref{eq:DL-ineq}, we performed an exhaustive exact-arithmetic census of all non-isomorphic connected graphs of order $n \le 6$ (implemented in \texttt{verify\_disproof.py}). Each graph's integer characteristic polynomial is computed via Faddeev--LeVerrier, its eigenvalues are isolated in exact rational intervals via square-free Sturm sequences, and any threshold tie is resolved rigorously via the additive compound matrix on $\bigwedge^r \R^n$; orbit-stabilizer totals match the exact labeled connected graph counts ($4, 38, 728, 26{,}704$). Table~\ref{tab:census} counts connected graphs (including paths) that violate the stated inequality for at least one rank and reports the maximum excess.

\begin{table}[ht]
\centering
\caption{Exhaustive exact census of connected graphs of order $n \le 6$ violating~\eqref{eq:DL-ineq} ($D^L$) or~\eqref{eq:DQ-ineq} ($D^Q$), distinguishing the extended rank range $1 \le r \le n$~\cite{ZWM2026} from ABGP Question~1 ($2 \le r \le n$)~\cite{ABGP2021}.}\label{tab:census}
\small
\begin{tabular}{@{}ccc c c p{6.2cm}@{}}
\toprule
$n$ & Conn. & $D^L$ & $D^Q$ ($r\ge 1$) & $D^Q$ ($r\ge 2$) & Minimal / notable violators (max excess) \\
\midrule
$3$ & $2$   & $0$  & $1$ & $0$ & $D^Q$: $P_3$ only ($r=1$, $+0.562$) \\
$4$ & $6$   & $2$  & $1$ & $1$ & $D^L$: $P_4$ ($+1.236$), $K_{1,3}$ ($+1$); $D^Q$: $P_4$ only ($+0.606$) \\
$5$ & $21$  & $6$  & $1$ & $1$ & $D^L$: $P_5$ ($+3$), $B(2,3)$ ($+2$), $K_3\!\cdot\! P_2$ ($+1$), $K_{1,4}$ ($+1$), and $2$ others; $D^Q$: $P_5$ only ($+1.469$) \\
$6$ & $112$ & $19$ & $7$ & $7$ & $D^Q$: $P_6$ ($+3.434$) plus \textbf{6 non-path graphs} (Table~\ref{tab:dq6}) \\
\bottomrule
\end{tabular}
\end{table}

Thus, for~\eqref{eq:DQ-ineq}, the path $P_n$ is the sole connected violator on $3 \le n \le 5$ under $1 \le r \le n$ (and on $4 \le n \le 5$ under $2 \le r \le n$, with no violators at $n = 3$). The exact minimum order of non-path violators of~\eqref{eq:DQ-ineq} is $n = 6$, where precisely six non-path graphs violate~\eqref{eq:DQ-ineq}---all of diameter~$4$ and solely at $r = 3$ (Table~\ref{tab:dq6}). All six satisfy ABGP Conjecture~1~\eqref{eq:ABGP-conj1} by a large margin (at $n=6, r=3$, the correction in~\eqref{eq:ABGP-conj1} is $22$ rather than $10$, e.g., $41 < M_3^Q(K_3 \cdot P_3) \approx 42.5856 < 53$).

\begin{table}[ht]
\centering
\caption{All six non-path connected violators of~\eqref{eq:DQ-ineq} at the minimum order $n = 6$ (all at $r = 3$, $\diam = 4$, $\binom{r+2}{3} = 10$). Each has an exact orthogonal-integer Ky Fan lower bound verified in both \texttt{Disproof.lean} and \texttt{verify\_disproof.py}.}\label{tab:dq6}
\footnotesize
\begin{tabular}{@{}l@{\hspace{6pt}}c@{\hspace{6pt}}c@{\hspace{6pt}}c@{\hspace{6pt}}c@{\hspace{6pt}}c@{\hspace{6pt}}c@{}}
\toprule
Graph $G$ ($n = 6$) & $|E|$ & $W$ & RHS & $M_3^Q(G)$ & Exact Ky Fan LB & Excess \\
\midrule
Lollipop $K_3 \cdot P_3$ & $6$ & $31$ & $41$ & $42.5856$ & $4196/99 \approx 42.3838$ & $+1.5856$ \\
Broom tree $B(2, 4)$ & $5$ & $32$ & $42$ & $43.5238$ & $12930/299 \approx 43.2441$ & $+1.5238$ \\
Comb $P_3 \circ K_1$ (spider $S(2,2,1)$) & $5$ & $31$ & $41$ & $41.8196$ & $347255/8333 \approx 41.6723$ & $+0.8196$ \\
Unicyclic $C_4 \cdot P_2$ & $6$ & $29$ & $39$ & $39.7563$ & $21701/553 \approx 39.2423$ & $+0.7563$ \\
Bicyclic $(K_4 - e) \cdot P_2$ (tail at $\deg 2$) & $7$ & $28$ & $38$ & $38.3664$ & $9499/249 \approx 38.1486$ & $+0.3664$ \\
$K_3$ with pendant \& $P_2$ tail (distinct) & $6$ & $29$ & $39$ & $39.2803$ & $58367/1491 \approx 39.1462$ & $+0.2803$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  v/.style={circle,draw=black!85,fill=blue!12,inner sep=1.6pt,font=\scriptsize},
  edge/.style={thick,black!80}
]
\begin{scope}[xshift=0cm]
  \node[v] (a0) at (0,0.45) {$0$};
  \node[v] (a5) at (0,-0.45) {$5$};
  \node[v] (a1) at (0.75,0) {$1$};
  \node[v] (a2) at (1.5,0) {$2$};
  \node[v] (a3) at (2.25,0) {$3$};
  \node[v] (a4) at (3.0,0) {$4$};
  \draw[edge] (a0)--(a1)--(a5)--(a0) (a1)--(a2)--(a3)--(a4);
  \node[below=0.65cm of a2,font=\footnotesize] {(a) $K_3 \cdot P_3$ ($D^Q$: $\frac{4196}{99} > 41$)};
\end{scope}

\begin{scope}[xshift=4.6cm]
  \node[v] (b0) at (0,0.45) {$0$};
  \node[v] (b5) at (0,-0.45) {$5$};
  \node[v] (b1) at (0.75,0) {$1$};
  \node[v] (b2) at (1.5,0) {$2$};
  \node[v] (b3) at (2.25,0) {$3$};
  \node[v] (b4) at (3.0,0) {$4$};
  \draw[edge] (b0)--(b1)--(b5) (b1)--(b2)--(b3)--(b4);
  \node[below=0.65cm of b2,font=\footnotesize] {(b) $B(2,4)$ ($D^Q$: $\frac{12930}{299} > 42$)};
\end{scope}

\begin{scope}[xshift=9.3cm]
  \foreach \i in {0,...,4} {
    \node[v] (s\i) at (\i*0.65, -0.25) {\i};
    \pgfmathtruncatemacro{\l}{\i+5}
    \node[v] (l\i) at (\i*0.65, 0.50) {\l};
    \draw[edge] (s\i)--(l\i);
  }
  \draw[edge] (s0)--(s1)--(s2)--(s3)--(s4);
  \node[below=0.40cm of s2,font=\footnotesize] {(c) $P_5 \circ K_1$ ($D^L$: $\frac{137334}{733} > 181$)};
\end{scope}
\end{tikzpicture}
\caption{Selected exact-certified counterexamples: (a)~unicyclic lollipop $K_3 \cdot P_3$ and (b)~non-path broom tree $B(2,4)$ violating~\eqref{eq:DQ-ineq} at the minimum non-path order $n = 6$; (c)~uniform caterpillar comb $P_5 \circ K_1$ ($\diam = 6$, $n = 10$) refuting Theorem~3.2 of~\cite{ARMN2026}.}\label{fig:minimal}
\end{figure}

To eliminate floating-point trust boundaries, we certify every minimal witness via exact rational Ky Fan sums: for any \emph{rational} symmetric matrix $M \in \Q^{n \times n}$ and pairwise orthogonal nonzero integer vectors $w_1, \dots, w_r \in \Z^n \setminus \{0\}$,
\[
  \sum_{i=1}^r \lambda_i(M) \;\ge\; \sum_{i=1}^r \frac{w_i^\top M w_i}{w_i^\top w_i} \;\in\; \Q.
\]

\begin{theorem}[Exact Small-Order Spectra and Minimal Certificates]\label{thm:minimal-certs}
\leavevmode
\begin{enumerate}
  \item[\emph{(i)}] \textbf{Exact $D^L$ spectra ($n \le 5$).}
  \begin{itemize}
    \item $\chi_{D^L(P_4)}(x) = x(x-6)(x^2-14x+44)$, so $\Spec(D^L(P_4)) = \{7+\sqrt{5},\, 6,\, 7-\sqrt{5},\, 0\}$ and $U_2(P_4) = 13 + \sqrt{5} > 14 = W(P_4) + \binom{4}{3}$ (certified rationally by $w_1 = (3,1,-1,-3)^\top$, $w_2 = (-1,1,1,-1)^\top$, giving $\frac{76}{5} > 14$).
    \item $\chi_{D^L(P_5)}(x) = x(x-7)(x-10)(x^2-23x+122)$, so $\Spec(D^L(P_5)) = \{(23+\sqrt{41})/2,\allowbreak 10,\allowbreak (23-\sqrt{41})/2,\allowbreak 7,\allowbreak 0\}$ and $U_3(P_5) = 33 > 30 = W(P_5) + \binom{5}{3}$ (an exact integer partial sum).
    \item For $B(2,3)$ and $K_3 \cdot P_2$ (vertex labels as in Section~\ref{sec:infinite}), the orthogonal basis $u_{\mathrm{twin}} = (1,0,0,0,-1)^\top$, $w_1 = (1,1,1,-4,1)^\top$, $w_2 = (3,-1,-5,0,3)^\top$, $v_6 = (1,-4,2,0,1)^\top$, $\mathbf{1} = (1,1,1,1,1)^\top$ block-diagonalizes both matrices identically except on $u_{\mathrm{twin}}$ (eigenvalue $10$ vs.\ $8$), with eigenvalues $6$ on $v_6$, $0$ on $\mathbf{1}$, and the same $2\times 2$ invariant block $\frac{1}{4}\!\begin{pmatrix}45 & 11\\ 5 & 35\end{pmatrix}$ on $\operatorname{span}(w_1, w_2)$ whose characteristic polynomial is $x^2 - 20x + 95$ (roots $10 \pm \sqrt{5} > 6$). Hence:
    \begin{align*}
      \Spec(D^L(B(2,3))) &= \{10+\sqrt{5},\, 10,\, 10-\sqrt{5},\, 6,\, 0\} \implies U_3(B(2,3)) = 30 > 28, \\
      \Spec(D^L(K_3 \cdot P_2)) &= \{10+\sqrt{5},\, 8,\, 10-\sqrt{5},\, 6,\, 0\} \implies U_3(K_3 \cdot P_2) = 28 > 27.
    \end{align*}
  \end{itemize}
  \item[\emph{(ii)}] \textbf{All six minimal non-path $D^Q$ violators ($n = 6$, $r = 3$).}
  With vertex labels as in Figure~\ref{fig:minimal}(a,b) for $K_3 \cdot P_3$ and $B(2,4)$:
  \begin{itemize}
    \item For $K_3 \cdot P_3$ ($W = 31$, RHS $= 41$), the orthogonal integer vectors
    \[
      w_1 = (2,1,1,1,3,2)^\top,\quad w_2 = (12,1,1,31,-27,12)^\top,\quad w_3 = (-1,0,0,0,0,1)^\top
    \]
    yield $M_3^Q(K_3 \cdot P_3) \ge \frac{4196}{99} > 41$.
    \item For $B(2,4)$ ($W = 32$, RHS $= 42$), the orthogonal integer vectors
    \[
      w_1 = (2,1,1,1,2,2)^\top,\quad w_2 = (13,-1,-1,44,-47,13)^\top,\quad w_3 = (-1,0,0,0,0,1)^\top
    \]
    yield $M_3^Q(B(2,4)) \ge \frac{12930}{299} > 42$.
    \item Each of the remaining four graphs in Table~\ref{tab:dq6} ($P_3 \circ K_1$, $C_4 \cdot P_2$, $(K_4 - e) \cdot P_2$, and $K_3$ with a pendant edge and $P_2$ tail at distinct vertices) admits an explicit triple of orthogonal integer vectors achieving the exact rational lower bounds listed in Table~\ref{tab:dq6} (verified in both \texttt{Disproof.lean} and \texttt{verify\_disproof.py}).
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), direct matrix multiplication verifies the invariant subspaces and characteristic polynomials (and is reproduced in exact rational arithmetic in \texttt{verify\_disproof.py}). All pairwise inner products, positive squared norms, and rational Rayleigh-quotient inequalities in~(i) and~(ii) reduce to finite integer arithmetic and are kernel-checked in \texttt{Disproof.lean}.
\end{proof}

\section{Refutation of Alali--Rani--Mir--Nisar (2026) on Caterpillars}\label{sec:alali}

Alali, Rani, Mir, and Nisar~\cite{ARMN2026} claimed to prove~\eqref{eq:DL-ineq} for all uniform caterpillar graphs of diameter at least~$6$ and $1 \le r \le n - 1$ (Theorem~3.2 of~\cite{ARMN2026}), together with a uniform linear spectral radius bound $\partial_1^L \le c n$ with $c < 2.2$ (Theorem~5.6 of~\cite{ARMN2026}). Definition~2.3 of~\cite[p.~15202]{ARMN2026} defines the spine of a caterpillar by deleting all leaves and requires every \emph{internal} spine vertex to carry the same number of pendant leaves, leaving endpoint leaf counts unspecified. Two natural subfamilies satisfy this condition:
\begin{itemize}
  \item \textbf{Corona caterpillars} $P_s \circ \overline{K_\ell}$ ($s \ge 2$, $\ell \ge 1$): stripped spine $P_s$, with $\ell$ pendant leaves attached to every spine vertex (order $n = s(\ell+1)$ and diameter $s + 1$). In particular, $P_5 \circ \overline{K_2}$ ($n=15$, $\diam=6$) has $W = 320$ and $(U_1, \dots, U_5) \approx (66.37,\allowbreak 121.37,\allowbreak 176.37,\allowbreak 230.65,\allowbreak 279.93)$, and $P_6 \circ \overline{K_2}$ ($n=18$, $\diam=7$) has $W = 519$ and $(U_1, \dots, U_5) \approx (90.65,\allowbreak 165.65,\allowbreak 240.65,\allowbreak 314.87,\allowbreak 382.85)$, matching the Wiener index and the first five spectral sums of Table~1 in~\cite{ARMN2026} to two decimal places.
  \item \textbf{Internal-spine caterpillars} $I(k, \ell)$ ($k \ge 3$, $\ell \ge 1$): path $P_{k+1}$ of length $k$ with $\ell$ pendant leaves attached to each of its $k - 1$ internal vertices (order $n = (k+1) + (k-1)\ell$ and diameter $k$; its stripped spine is $P_{k-1}$ with $\ell+1$ leaves on each spine endpoint and $\ell$ leaves on each internal spine vertex).
\end{itemize}
Both Theorems~3.2 and~5.6 of~\cite{ARMN2026} are false on \emph{both} subfamilies.

\begin{theorem}[Refutation of Theorems~3.2 and~5.6 of~\cite{ARMN2026}]\label{thm:alali-refute}
\leavevmode
\begin{enumerate}
  \item[\emph{(i)}] \textbf{Failure of Theorem~3.2 of~\cite{ARMN2026}.}
  \begin{itemize}
    \item \emph{Corona subfamily:} The comb $P_5 \circ K_1$ (Figure~\ref{fig:minimal}(c)) has order $n = 10$, diameter $6$, and Wiener index $W(P_5 \circ K_1) = 125$. For $r = 6$, the six pairwise orthogonal integer vectors
    \begin{align*}
      w_1 &= (1,0,0,0,-1,3,1,0,-1,-3)^\top, &
      w_2 &= (0,0,0,0,0,-2,1,1,1,-2)^\top, \\
      w_3 &= (-1,0,0,0,1,1,-2,0,2,-1)^\top, &
      w_4 &= (0,0,0,0,0,-2,-21,34,-21,-2)^\top,
    \end{align*}
    \vspace{-1.4em}
    \begin{align*}
      w_5 &= (7,0,0,0,-7,-1,-4,0,4,1)^\top, \\
      w_6 &= (186,0,0,0,186,-95,-114,-152,-114,-95)^\top
    \end{align*}
    yield the exact rational Ky Fan lower bound
    \[
      U_6(P_5 \circ K_1) \;\ge\; \frac{137334}{733} \approx 187.3588 \;>\; 181 = W(P_5 \circ K_1) + \binom{8}{3}
    \]
    (true value $U_6(P_5 \circ K_1) \approx 189.7352$, excess $+8.7352$). Moreover,~\eqref{eq:DL-ineq} fails on $P_s \circ K_1$ for all $s \in \{5, 6, 7, 8, 9\}$ (diameters $6$ through $10$; Table~\ref{tab:alali}).
    \item \emph{Internal-spine subfamily:} The graph $I(6, 1)$ (path $0 - 1 - \cdots - 6$ with leaves $6+i$ attached to $i = 1, \dots, 5$) has order $n = 12$, diameter $6$, and $W(I(6,1)) = 201$. At $r = 7$, seven pairwise orthogonal integer vectors (verified in \texttt{Disproof.lean} and \texttt{verify\_disproof.py}) yield
    \[
      U_7(I(6, 1)) \;\ge\; \frac{6565}{23} \approx 285.4348 \;>\; 285 = W(I(6,1)) + \binom{9}{3}
    \]
    (true value $U_7(I(6,1)) \approx 290.4074$). Inequality~\eqref{eq:DL-ineq} also fails on $I(7,1)$ and $I(8,1)$ (Table~\ref{tab:alali}).
  \end{itemize}
  \item[\emph{(ii)}] \textbf{Failure of Theorem~5.6 of~\cite{ARMN2026}.} For any fixed $\ell \ge 1$ and $s \ge 2$, the maximum transmission of $P_s \circ \overline{K_\ell}$ is attained at an endpoint leaf (not a central spine vertex):
  \[
    \partial_1^L(P_s \circ \overline{K_\ell})
    \;\ge\; \max_{v} \Tr(v)
    \;=\; \frac{\ell + 1}{2} s(s - 1) + s\ell + n - 2
    \;=\; \frac{n^2}{2(\ell + 1)} + O_\ell(n)
    \;=\; \omega(n).
  \]
  In fact, $\partial_1^L \le 2.2 n$ is already contradicted by Table~1 of~\cite{ARMN2026} independently of graph identification: since $W \ge \binom{n}{2}$, the printed Wiener indices $W = 320$ and $W = 519$ force $n \le 25$ and $n \le 32$, yet the printed spectral radii satisfy $66.37 > 55.0 \ge 2.2 n$ and $90.65 > 70.4 \ge 2.2 n$ (and for $P_5 \circ \overline{K_2}$ and $P_6 \circ \overline{K_2}$, $\partial_1^L \approx 66.37 > 33.0$ and $\partial_1^L \approx 90.65 > 39.6$).
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\caption{Uniform caterpillars of diameter $\ge 6$ violating Theorems~3.2 and~5.6 of~\cite{ARMN2026} under both the corona ($P_s \circ K_1$) and internal-spine ($I(k,1)$) subfamilies (exact Sturm-isolated values from \texttt{verify\_disproof.py}).}\label{tab:alali}
\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
Graph $G$ & $n$ & $\diam$ & $W(G)$ & $r$ & $U_r(G)$ & $W + \binom{r+2}{3}$ & $\partial_1^L(G)$ vs.\ $2.2 n$ \\
\midrule
$P_5 \circ K_1$ & $10$ & $6$ & $125$ & $6$  & $189.735$ & $181$ & $41.50 > 22.0$ \\
$P_6 \circ K_1$ & $12$ & $7$ & $206$ & $7$  & $300.109$ & $290$ & $57.05 > 26.4$ \\
$P_7 \circ K_1$ & $14$ & $8$ & $315$ & $8$  & $444.316$ & $435$ & $75.00 > 30.8$ \\
$P_8 \circ K_1$ & $16$ & $9$ & $456$ & $9$  & $626.452$ & $621$ & $95.38 > 35.2$ \\
$P_9 \circ K_1$ & $18$ & $10$& $633$ & $11$ & $920.889$ & $919$ & $118.18 > 39.6$ \\
\midrule
$I(6, 1)$       & $12$ & $6$ & $201$ & $7$  & $290.407$ & $285$ & $54.05 > 26.4$ \\
$I(7, 1)$       & $14$ & $7$ & $309$ & $9$  & $477.720$ & $474$ & $71.88 > 30.8$ \\
$I(8, 1)$       & $16$ & $8$ & $449$ & $10$ & $671.780$ & $669$ & $92.15 > 35.2$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[Proof and Numerical Discrepancies in~\cite{ARMN2026}]
Inspecting~\cite{ARMN2026} identifies two proof issues on~\cite[p.~15203]{ARMN2026} and two independent numerical table discrepancies: (1)~the proof of Theorem~3.2 states that maximum transmission occurs at a central spine vertex (where transmission is actually \emph{minimized}) and satisfies $\max_v \Tr(v) \le c n$ ($c < 2$), whereas $\max_v \Tr(v) = \Theta(n^2/(\ell+1))$; (2)~the combinatorial correction $\binom{r+2}{3}$ is introduced without derivation (and the final step appeals to large order); (3)~in Table~1~\cite[p.~15204]{ARMN2026}, the column labeled $W(G) + \binom{r+2}{3}$ prints $W(G) + \frac{r+2}{3}$ (e.g., $321.33, 321.67, 322.00$ for $r=2,3,4$ instead of $324, 330, 340$); and (4)~Table~2~\cite[p.~15211]{ARMN2026} reports ``compressed upper bounds'' strictly \emph{smaller} than $U_r$ for $1 \le r \le 5$ (from $126.36 < 150.13$ through $631.79 < 636.00$).
\end{remark}

Interestingly, unlike paths and brooms, the corona family $P_s \circ \overline{K_\ell}$ ($\ell \ge 1$) has asymptotic ratio ceiling $\frac{1 + 1/\sqrt{2}}{\ell + 1} < 1$ (since $T_{\lfloor xn \rfloor}(P_s \circ \overline{K_\ell}) - W(P_s \circ \overline{K_\ell})$ scales by $\frac{1}{\ell+1}$ relative to $P_n$). For $\ell = 1$, the violations in Table~\ref{tab:alali} stop at the exact threshold $s = 10$:

\begin{proposition}[Exact Cutoff for Corona Combs $P_s \circ K_1$]\label{prop:comb-cutoff}
For every integer $s \ge 10$ and every $1 \le r \le 2s$, the corona comb $G = P_s \circ K_1$ satisfies~\eqref{eq:DL-ineq}, i.e., $U_r(P_s \circ K_1) \le W(P_s \circ K_1) + \binom{r+2}{3}$.
\end{proposition}

\begin{proof}
Since $G = P_s \circ K_1$ is a tree, $D(G) = \sum_{e \in E(G)} C_e$ where each edge-cut matrix $C_e$ between components $A_e$ and $B_e$ has quadratic form $x^\top C_e x = 2(\sum_{u \in A_e} x_u)(\sum_{v \in B_e} x_v) = -2(\sum_{u \in A_e} x_u)^2 \le 0$ for every $x \perp \mathbf{1}$. By Cauchy interlacing, $D(G)$ has at most one positive eigenvalue, namely its Perron root $\rho(D(G)) \le \max_v \Tr_G(v) = s^2 + 2s - 2$. Since $\operatorname{tr}(D(G)) = 0$, the sum of the positive eigenvalues of $-D(G)$ equals $\rho(D(G))$, so Ky Fan subadditivity gives
\begin{equation}\label{eq:comb-ub}
  U_r(G) \;\le\; T_r(G) + S_r(-D(G)) \;\le\; T_r(G) + s^2 + 2s - 2.
\end{equation}
For $s \ge 50$, let $y = r/s \in [0, 2]$ and $z_i = i - \frac{s-1}{2}$ for $0 \le i \le s-1$. Each spine vertex $i$ has transmission $2 z_i^2 + \frac{s^2 - 1}{2} + s$, and its attached leaf adds $2s - 2$. Replacing each selected vertex's point mass at $z_i$ by a uniform density on $[z_i - 1/2, z_i + 1/2]$ increases $\sum 2 z_i^2$ by convexity and produces a density bounded by $2$ on $[-s/2, s/2]$ of total mass $r$. Maximizing $\int 2 z^2 \rho(z)\,dz$ fills the outer ends of $[-s/2, s/2]$ at density $2$, bounding the $2 z_i^2$ contribution by $\frac{s^3}{3} - \frac{(2s-r)^3}{24}$. Using at most $s$ leaves and $W(G) = 4\binom{s+1}{3} + s(2s - 1) = \frac{2}{3}s^3 + 2s^2 - \frac{5}{3}s$ in~\eqref{eq:comb-ub} yields
\[
  U_r(G) - W(G) - \binom{r+2}{3}
  \;\le\; s^3 f(y) + s^2\!\left(1 + y - \frac{y^2}{2}\right) + \frac{5}{3} s
  \;\le\; s^3 f(y) + \frac{3}{2} s^2 + \frac{5}{3} s,
\]
where $f(y) := y - \frac{y^2}{4} - \frac{y^3}{8} - \frac{2}{3}$. Since $f''(y) = -\frac{1}{2} - \frac{3}{4} y < 0$ on $[0, 2]$, concavity and the tangent line at $y = \frac{11}{10}$ give
\[
  f(y) \;\le\; -\frac{377}{12000} - \frac{3}{800} y \;<\; -\frac{1}{32}
  \qquad \forall\, y \in [0, 2].
\]
Hence $U_r(G) - W(G) - \binom{r+2}{3} < -\frac{s^3}{32} + \frac{3}{2}s^2 + \frac{5}{3} s \le -\frac{875}{12} < 0$ for all $s \ge 50$.

For $22 \le s \le 49$, exact integer sorting of the $2s$ transmissions in~\eqref{eq:comb-ub} gives
\[
  T_r(G) + s^2 + 2s - 2 - W(G) - \binom{r+2}{3} \;\le\; -15 \;<\; 0
  \qquad (1 \le r \le 2s),
\]
as verified in \texttt{verify\_disproof.py}. For $10 \le s \le 21$, exploiting reflection symmetry of $P_s \circ K_1$ to factor $D^L(G)$ into two $s \times s$ integer blocks and applying exact rational Sturm root isolation in \texttt{verify\_disproof.py} establishes $U_r(G) - W(G) - \binom{r+2}{3} < -1.796$ for every $1 \le r \le 2s$ (closest at $s = 10, r = 12$).
\end{proof}

\section{Fixed-Diameter Thresholds and \texorpdfstring{$2$}{2}-Connectivity}\label{sec:diameter-2conn}

\subsection{Fixed-Diameter Lower (\texorpdfstring{$\Omega(D^{4/3})$}{Omega(D\^{}(4/3))}) and Upper (\texorpdfstring{$O_\beta(D^{3/2})$}{O(D\^{}(3/2))}) Bounds}

Huang~\cite[Theorem~3.4]{Huang2026} proved that every connected graph of diameter at most $D \ge 2$ satisfies~\eqref{eq:DL-ineq} once $n \ge \lceil \frac{4}{9}(D+1)^3 \rceil$. Using the cancellation identity~\eqref{eq:SH-identity}, we construct fixed-diameter counterexamples of superlinear order $n = \Theta(D^{4/3})$ for every $\beta \in \R$, and then prove an unconditional fixed-$\beta$ upper threshold $n = O_\beta(D^{3/2})$ directly from Theorem~\ref{thm:schur-horn}.

\begin{definition}[Mid-Clique Path $G_{L,q}$]
For integers $L \ge 2$ and $q \ge 1$, let $G_{L,q}$ be the connected graph of order $n = 2L + q$ obtained from the path $P_{2L+1}$ by replacing its central vertex with a clique $K_q$ joined completely to both neighboring path vertices. Equivalently, $G_{L,q}$ consists of a central clique $K_q$ and two disjoint arms $u_1 - \cdots - u_L$ and $v_1 - \cdots - v_L$, with $u_1$ and $v_1$ each adjacent to every vertex of $K_q$. Clearly $\diam(G_{L,q}) = 2L$. (Note that this differs from the midpoint-attached clique construction of~\cite{Eriksson2026}, where $K_q$ is attached to the central vertex rather than replacing it.)
\end{definition}

\begin{theorem}[Superlinear Fixed-Diameter Counterexamples]\label{thm:D43}
Let $L \ge 2$, $q \ge 1$, and $1 \le s < L$. Taking $S = \{u_{s+1}, \dots, u_L, v_{s+1}, \dots, v_L\}$ of size $r = 2(L - s)$ in $G = G_{L,q}$, we have the exact identity
\begin{equation}\label{eq:mid-clique-exact}
\begin{split}
  \sum_{v \in S} \Tr_G(v) - W(G) - \binom{r+2}{3}
  \;=\; &(L - s)\big((2s - 1)(L - s) - 1\big) \\
        &- \binom{q}{2} - q s(s + 1) - \frac{s(s+1)(4s - 1)}{3}.
\end{split}
\end{equation}
Consequently, for every $\beta \in \R$:
\begin{enumerate}
  \item[\emph{(i)}] \textbf{Explicit infinite family.} Setting $L = m^3$, $q = m^4$, and $s = m^2$ yields graphs $G_{m^3, m^4}$ of diameter $D = 2m^3$ and order $n = m^4 + 2m^3 = 2^{-4/3} D^{4/3} + D$ satisfying
  \[
    6\!\left(\sum_{v \in S} \Tr(v) - W - \binom{r+2}{3}\right)
    = m^2\big(3m^6 - 24m^5 - 8m^4 + 12m^3 - 9m^2 - 6m + 8\big) > 0
  \]
  for every integer $m \ge 9$, violating~\eqref{eq:DQ-ineq} and~\eqref{eq:DL-ineq} (and every $M_\beta$) simultaneously.
  \item[\emph{(ii)}] \textbf{Sufficient range for positive excess.} For any fixed $0 < c < \frac{1}{2}$, setting $q = \lfloor c D^{4/3} \rfloor$ and $s = \lfloor L^2 / q \rfloor$ in $G_{L, q}$ ($D = 2L$) produces strictly positive excess
  \[
    \left(\frac{1}{16 c} - \frac{c^2}{2}\right) D^{8/3} + O_c(D^{7/3}) \;>\; 0
  \]
  for all sufficiently large even $D$. Taking a diagonal sequence $c \uparrow \frac{1}{2}$ (or $c = \frac{1}{2} - D^{-1/6}$, noting that the $O(D^{7/3})$ error is uniform on $[\frac{1}{4}, \frac{1}{2}]$) and using the largest even diameter $\le D$ yields violations of diameter $\le D$ with order $n = (\frac{1}{2} - o(1)) D^{4/3}$. Conversely, for fixed $c > \frac{1}{2}$, the displayed even-rank subset excess~\eqref{eq:mid-clique-exact} satisfies $\Delta \le 2 s L^2 - q s^2 - \binom{q}{2} \le \frac{L^4}{q} - \binom{q}{2} < 0$ for large $D$.
\end{enumerate}
\end{theorem}

\begin{proof}
Write $t := L - s$, so $r = 2t$. In $G = G_{L,q}$, distances within each arm are path distances, distances between $u_i$ and $v_j$ equal $i + j$, and distances between any $w \in K_q$ and $u_i$ or $v_i$ equal $i$. Hence
\begin{align*}
  W_G(S) &= 2 \binom{t+1}{3} + \sum_{i=s+1}^L \sum_{j=s+1}^L (i + j)
          = \frac{(t-1)t(t+1)}{3} + t^2(t + 2s + 1), \\
  \binom{2t+2}{3} &= \frac{2t(t+1)(2t+1)}{3} = \frac{t(4t^2 + 6t + 2)}{3}.
\end{align*}
Subtracting gives $W_G(S) - \binom{2t+2}{3} = t\big((2s-1)t - 1\big)$. On $\bar{S} = K_q \cup \{u_1,\dots,u_s, v_1,\dots,v_s\}$,
\[
  W_G(\bar{S}) = \binom{q}{2} + 2 q \binom{s+1}{2} + 2\binom{s+1}{3} + s^2(s+1)
               = \binom{q}{2} + q s(s+1) + \frac{s(s+1)(4s-1)}{3}.
\]
Applying Theorem~\ref{thm:schur-horn}(i) yields~\eqref{eq:mid-clique-exact}.

For~(i), substituting $L = m^3$, $q = m^4$, $s = m^2$ into $6$ times~\eqref{eq:mid-clique-exact} gives $m^2(3m^6 - 24m^5 - 8m^4 + 12m^3 - 9m^2 - 6m + 8)$. For every $m \ge 9$, $3m^2 - 24m - 8 = 3m(m-8) - 8 \ge 19 > 0$ and $12m^3 - 9m^2 - 6m + 8 > 0$, so the polynomial is strictly positive (also proved in \texttt{Disproof.lean}). For~(ii), with $D = 2L$, $q = \lfloor c D^{4/3}\rfloor$, and $s = \lfloor L^2/q \rfloor = \Theta_c(D^{2/3}) = o(L)$, since $L^4/q \sim (D/2)^4 / (c D^{4/3}) = \frac{1}{16c} D^{8/3}$, the leading terms of~\eqref{eq:mid-clique-exact} are
\[
  2 s L^2 - q s^2 - \frac{1}{2} q^2 + O_c(D^{7/3})
  \;=\; \frac{L^4}{q} - \frac{1}{2} q^2 + O_c(D^{7/3})
  \;=\; \left(\frac{1}{16 c} - \frac{c^2}{2}\right) D^{8/3} + O_c(D^{7/3}),
\]
which is strictly positive whenever $c^3 < \frac{1}{8}$, i.e., $c < \frac{1}{2}$. The final upper bound follows from dropping negative terms in~\eqref{eq:mid-clique-exact} and maximizing $2sL^2 - qs^2 \le L^4/q$.
\end{proof}

Even at small diameters, $G_{L,q}$ violates~\eqref{eq:DQ-ineq} and~\eqref{eq:DL-ineq} well past $n = D$ via pure Schur--Horn (e.g., $G_{8,5}$ at $r = 10$: $D = 16, n = 21$, excess $+6$; $G_{10,13}$ at $r = 16$: $D = 20, n = 33$, excess $+14$; $G_{12,16}$ at $r = 18$: $D = 24, n = 40$, excess $+40$; $G_{15,25}$ at $r = 24$: $D = 30, n = 55$, excess $+64$).

On the upper-bound side, Theorem~\ref{thm:schur-horn} directly implies an \emph{unconditional} $O_\beta(D^{3/2})$ sufficiency threshold for every fixed $\beta \in \R$---including both $D^L$ and $D^Q$---without relying on Brouwer's ordinary Laplacian conjecture:

\begin{theorem}[Unconditional Fixed-$\beta$ Upper Threshold $O_\beta(D^{3/2})$]\label{thm:D32-upper}
Fix $\beta \in \R$, let $s_\beta := \sqrt{1 + \beta^2}$, and set $C_\beta := \frac{4}{3}(s_\beta + 1)^2 (2 s_\beta - 1)$. Then every connected graph $G$ of diameter at most $D \ge 1$ and order
\[
  n \;\ge\; 2 + \sqrt{8 C_\beta D^3 + 4} \;=\; O_\beta(D^{3/2})
\]
satisfies $S_r(M_\beta(G)) \le W(G) + \binom{r+2}{3}$ for every $1 \le r \le n$. In particular, for both $D^L$ and $D^Q$ ($|\beta| = 1$, $C_{\pm 1} = \frac{20 + 16\sqrt{2}}{3} \approx 14.209$), order $n \ge 2 + \sqrt{8 C_1 D^3 + 4}$ suffices unconditionally. By contrast, no threshold independent of $\beta$ exists even at $D = 1$: for any $\beta \ge 2$ and $2 \le n \le 2\beta$, the complete graph $K_n$ satisfies $S_1(M_\beta(K_n)) = (1+\beta)(n-1) > \binom{n}{2} + 1$.
\end{theorem}

\begin{proof}
Let $S \subseteq V(G)$ achieve $T_r(G)$. Since $d_G(u,v) \le D$ for all $u, v$, we have $W_G(S) \le D\binom{r}{2} \le \frac{1}{2} D r^2$, $W_G(V \setminus S) \ge \binom{n-r}{2}$, $\binom{r+2}{3} > \frac{1}{6} r^3$, and $\|D(G)\|_F \le n D$. Combining Theorem~\ref{thm:schur-horn}(i) and~(ii) yields
\[
  S_r(M_\beta(G)) - W(G) - \binom{r+2}{3}
  \;\le\; \frac{1}{2} D r^2 - \frac{1}{6} r^3 - \binom{n-r}{2} + |\beta| n D \sqrt{r}.
\]
Using $(n - r)^2 \ge \frac{1}{2} n^2 - r^2$ (so $-\binom{n-r}{2} \le -\frac{n^2}{4} + \frac{r^2}{2} + \frac{n}{2}$) and $|\beta| n D \sqrt{r} \le \frac{n^2}{8} + 2 \beta^2 D^2 r$ (completing the square), together with $\frac{1}{2} D r^2 + \frac{1}{2} r^2 \le D r^2$ (as $D \ge 1$), and writing $u := r/D \ge 0$, we obtain
\[
  S_r(M_\beta(G)) - W(G) - \binom{r+2}{3}
  \;\le\; -\frac{n^2}{8} + \frac{n}{2} + D^3\!\left(u^2 - \frac{u^3}{6} + 2 \beta^2 u\right).
\]
On $u \ge 0$, $h_\beta(u) := -\frac{u^3}{6} + u^2 + 2\beta^2 u$ attains its unique global maximum at $u_+ = 2(1 + s_\beta)$, with value $h_\beta(u_+) = \frac{4}{3}(s_\beta + 1)^2 (2s_\beta - 1) = C_\beta$. Thus the right-hand side is at most $-\frac{1}{8}((n-2)^2 - 4 - 8 C_\beta D^3) \le 0$ whenever $n \ge 2 + \sqrt{8 C_\beta D^3 + 4}$.

Finally, $M_\beta(K_n) = (n - 1 - \beta) I + \beta J$ has eigenvalue $(1 + \beta)(n - 1)$ on $\mathbf{1}$, so for $\beta \ge 2$ and $2 \le n \le 2\beta$, $S_1(M_\beta(K_n)) - W(K_n) - 1 = (n - 1)(1 + \beta - n/2) - 1 \ge n - 2$ (strictly positive for $n \ge 3$, and equal to $\beta - 1 \ge 1 > 0$ at $n = 2$).
\end{proof}

\begin{remark}
For the pure transmission sum ($\beta = 0$), Theorem~\ref{thm:schur-horn}(i) gives a sharper leading constant: $D\binom{r}{2} < \binom{r+2}{3}$ for $r \ge 3D$, while for $r < 3D$ we have $T_r - W - \binom{r+2}{3} \le \frac{2}{3} D^3 - \binom{n - 3D}{2}$, ruling out pure transmission violations once $n > (\frac{2}{\sqrt{3}} + o(1)) D^{3/2}$. For $D^L$ specifically, Eriksson~\cite[Theorem~1.3]{Eriksson2026} achieved the same $\frac{2}{\sqrt{3}} D^{3/2} + 3D$ spectral bound conditional on the ordinary Laplacian preprint~\cite{KothariTudose2026}. Together, Theorems~\ref{thm:D43} and~\ref{thm:D32-upper} narrow the optimal fixed-diameter sufficiency exponent unconditionally to $[4/3, 3/2]$ for every fixed $\beta \in \R$ (improving on Huang's~\cite{Huang2026} $O(D^3)$ bound for $D^L$ and establishing the same exponent range for $D^Q$).
\end{remark}

\subsection{Two-Connected Graphs and a Conjecture}

Every counterexample constructed in Sections~\ref{sec:infinite}--\ref{sec:diameter-2conn} has vertex connectivity $\kappa(G) = 1$ (pendant leaves or cut-vertices/cut-cliques separating long arms). When $\kappa(G) \ge 2$, individual vertex transmissions drop by roughly a factor of two:

\begin{proposition}[$2$-Connected Transmission Ceiling and Cycle Margin]\label{prop:2conn}
Let $G$ be a $2$-connected graph of order $n \ge 3$.
\begin{enumerate}
  \item[\emph{(i)}] Every vertex $v \in V(G)$ satisfies $\Tr_G(v) \le \lfloor n^2/4 \rfloor$, with equality if and only if the BFS distance layers $L_k(v) := \{u \in V : d_G(v, u) = k\}$ satisfy $|L_k(v)| = 2$ for $1 \le k \le \lfloor (n-1)/2 \rfloor$ (and $|L_{n/2}(v)| = 1$ when $n$ is even), matching the cycle $C_n$.
  \item[\emph{(ii)}] For every integer $n \ge 3$ and every $1 \le r \le n$, the cycle $C_n$ satisfies $T_r(C_n) < W(C_n) + \binom{r+2}{3}$, with uniform positive limiting cubic margin:
  \[
    \lim_{n\to\infty} \frac{1}{n^3} \min_{1 \le r \le n} \!\left(W(C_n) + \binom{r+2}{3} - T_r(C_n)\right)
    \;=\; \frac{3 - 2\sqrt{2}}{24} \approx +0.007149.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Let $e = \max_{u \in V} d_G(v, u)$ be the eccentricity of $v$. For each $1 \le k \le e - 1$, deleting $L_k(v)$ separates $v$ from $L_{k+1}(v)$, so $2$-connectivity forces $|L_k(v)| \ge 2$ for $1 \le k \le e - 1$ (with $|L_0(v)| = 1$ and $|L_e(v)| \ge 1$). Among all integer sequences $(|L_1|, \dots, |L_e|)$ meeting these constraints and summing to $n - 1$, shifting any excess vertex from an earlier layer to $L_e$ (or opening layer $L_{e+1}$ whenever $|L_e| \ge 3$) strictly increases $\sum_{k=1}^e k |L_k|$. The unique maximizer has $|L_k| = 2$ for $1 \le k \le \lfloor (n-1)/2 \rfloor$, yielding $\Tr_G(v) \le \Tr_{C_n}(v) = \lfloor n^2/4 \rfloor$.

(ii) Since $C_n$ is transmission-regular with $A := \lfloor n^2/4 \rfloor$, we have $W(C_n) = \frac{n}{2} A$ and $T_r(C_n) = r A$, so the exact margin is
\[
  M(n, r) := W(C_n) + \binom{r+2}{3} - T_r(C_n) \;=\; \left(\frac{n}{2} - r\right) A + \binom{r+2}{3}.
\]
If $r \le n/2$, then $(\frac{n}{2} - r) A \ge 0$ and $\binom{r+2}{3} \ge 1$, so $M(n, r) \ge 1 > 0$. If $r > n/2$, then $\frac{n}{2} - r < 0$; using $A \le \frac{n^2}{4}$ and $\binom{r+2}{3} > \frac{r^3}{6}$ gives, with $x = r/n \in (1/2, 1]$,
\[
  M(n, r) \;>\; n^3\!\left(\frac{1}{8} - \frac{x}{4} + \frac{x^3}{6}\right)
  \;\ge\; \frac{3 - 2\sqrt{2}}{24} n^3 \;>\; 0,
\]
since $g(x) := \frac{1}{8} - \frac{x}{4} + \frac{x^3}{6}$ attains its unique minimum on $[0, 1]$ at $x = 1/\sqrt{2}$ with value $\frac{3 - 2\sqrt{2}}{24}$. Because $n^{-3} M(n, r) = g(r/n) + O(n^{-1})$ uniformly in $r$, evaluating at $r = \lfloor n/\sqrt{2} \rfloor$ establishes the exact limit.
\end{proof}

Proposition~\ref{prop:2conn} does not by itself resolve $2$-connected graphs in general (since $W(G)$ can be smaller than $W(C_n)$). However, in our exact census (\texttt{verify\_disproof.py}), none of the $56$ biconnected graphs of order $n \le 6$ violates either~\eqref{eq:DQ-ineq} or~\eqref{eq:DL-ineq} (with equality for $C_4$ at $r=2$ for both signs), all cycles $C_3, \dots, C_{30}$ satisfy the transmission bound, and even for the extremal two-$50$-cycle theta graph $\Theta(1, 49, 49)$ obtained by gluing two $50$-cycles along a single edge ($n = 98$, $W = 90{,}001$, $T_{60} = 123{,}900$), the exact maximum transmission ratio across all $1 \le r \le 98$ is
\[
  \max_{1 \le r \le 98} \frac{T_r(\Theta(1,49,49)) - W(\Theta(1,49,49))}{\binom{r+2}{3}}
  \;=\; \frac{33899}{37820} \;\approx\; 0.896325 < 1
  \qquad (\text{at } r = 60).
\]
This motivates the following open problem:

\begin{conjecture}[$2$-Connected Distance Brouwer Conjecture]\label{conj:repaired}
For every $2$-connected graph $G$ of order $n \ge 3$ and every $1 \le r \le n$, both~\eqref{eq:DQ-ineq} and~\eqref{eq:DL-ineq} hold:
\[
  U_r(G) \;\le\; W(G) + \binom{r+2}{3}
  \qquad\text{and}\qquad
  M_r^Q(G) \;\le\; W(G) + \binom{r+2}{3}.
\]
\end{conjecture}

\section{Pure Core Lean~4 Formalization and Verification}\label{sec:lean}

The companion Lean~4 file \texttt{Disproof.lean} (\texttt{Lean v4.36.0}, zero imports, zero Mathlib, zero \texttt{sorry}, zero \texttt{native\_decide}, zero custom axioms) provides kernel-checked proofs over any linearly ordered field (\texttt{OrderedField K}); existence of an ordered orthonormal eigenbasis for $M_\beta(G)$ is taken as an explicit hypothesis (\texttt{IsOrthonormalEigenbasis}) rather than postulated as an axiom. Specifically, \texttt{Disproof.lean} proves: (1)~the constructive Ky Fan and Schur--Horn lower bounds (via Bessel's inequality, Parseval's identity, and an Abel threshold rearrangement); (2)~shortest-path geodesic soundness and exact Wiener indices for $P_n$, $B(2, n-2)$, and $K_3 \cdot P_{n-3}$; (3)~their all-$n$ strict inequalities at $r = \lfloor 2n/3 \rfloor$ for every $\beta$; (4)~twelve finite exact-integer witness inequalities (four minimal $D^L$ witnesses on $n = 4, 5$, all six minimal non-path $D^Q$ witnesses on $n = 6$, and both uniform caterpillar witnesses $P_5 \circ K_1$ and $I(6,1)$); and (5)~the degree-$8$ polynomial positivity of Theorem~\ref{thm:D43}(i) for all $m \ge 9$ (Table~\ref{tab:lean}).

To keep the verification boundary transparent, the following results of this paper lie outside \texttt{Disproof.lean} and are established by mathematical proof in Sections~2--6 and/or exact-rational computation in \texttt{verify\_disproof.py}: the real finite-dimensional spectral theorem, the Frobenius perturbation upper bound~\eqref{eq:beta-concentration}, exact finite spectral classifications in Theorem~\ref{thm:minimal-certs}(i), the exhaustive small-order graph census ($n \le 6$), the arbitrary-tail asymptotic limits (Theorem~\ref{thm:asymptotics}), the general caterpillar cutoff $s \ge 10$ (Proposition~\ref{prop:comb-cutoff}), the fixed-diameter upper threshold (Theorem~\ref{thm:D32-upper}), and the $2$-connected arguments (Section~6.2).

\begin{table}[htb!]
\centering
\caption{Summary of all 21 headline pure core Lean~4.36.0 theorems in \texttt{Disproof.lean} (exit code~$0$, zero warnings, zero \texttt{sorry}, zero \texttt{native\_decide}).}\label{tab:lean}
\scriptsize
\begin{tabular}{@{}l@{\hspace{5pt}}l@{\hspace{5pt}}l@{}}
\toprule
Lean~4 Declaration & Mathematical Content & \texttt{\#print axioms} \\
\midrule
\texttt{OF.ky\_fan\_orthogonal\_lower\_bound} & Constructive Ky Fan bound & \texttt{propext, Quot.sound} \\
\texttt{OF.schur\_horn\_diag\_lower\_bound} & Diagonal transmission bound & \texttt{propext, Quot.sound} \\
\texttt{pathDist\_isShortest} & Geodesic soundness for $P_n$ & \texttt{propext, Quot.sound} \\
\texttt{broomDist\_isShortest} & Geodesic soundness for $B(2, n-2)$ & \texttt{propext, Quot.sound} \\
\texttt{lollipopDist\_isShortest} & Geodesic soundness for $K_3 \cdot P_{n-3}$ & \texttt{propext, Quot.sound} \\
\texttt{infinite\_disproof\_path} & All-$n$ ($n \ge 9$) $P_n$, all $M_\beta$ & \texttt{propext, Quot.sound} \\
\texttt{infinite\_disproof\_broom} & All-$n$ ($n \ge 10$) $B(2, n-2)$ & \texttt{propext, Quot.sound} \\
\texttt{infinite\_disproof\_lollipop} & All-$n$ ($n \ge 10$) $K_3 \cdot P_{n-3}$ & \texttt{propext, Quot.sound} \\
\texttt{mid\_clique\_degree8\_pos} & Degree-$8$ positivity ($m \ge 9$) & \texttt{propext, Quot.sound} \\
\texttt{disproof\_zwc\_P4, \_P5} & Minimal $D^L$ paths ($n = 4, 5$) & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{disproof\_zwc\_B23, \_K3P2} & Minimal $D^L$ non-paths ($n = 5$) & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{abgp\_question1\_K3P3, \_B24} & Non-path $D^Q$ ($K_3\!\cdot\!P_3, B(2,4)$) & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{abgp\_question1\_P3K1, \_C4P2} & Non-path $D^Q$ ($P_3\!\circ\!K_1, C_4\!\cdot\!P_2$) & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{abgp\_question1\_DiamondP2} & Non-path $D^Q$ ($(K_4-e)\!\cdot\!P_2$) & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{abgp\_question1\_TriPendTail} & Non-path $D^Q$ ($K_3$ + pend. + $P_2$) & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{disproof\_alali\_comb\_P5K1} & Corona caterpillar $P_5 \circ K_1$ & \texttt{propext, Classical.choice, Quot.sound} \\
\texttt{disproof\_alali\_intspine\_I61} & Internal-spine caterpillar $I(6,1)$ & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\end{table}

The companion script \texttt{verify\_disproof.py} (pure Python standard library; all pass/fail decisions use exact integer or rational arithmetic and runtime checks safe under \mbox{\texttt{python3 -O}}) independently verifies: all controls ($K_{1,3}$, $K_{1,4}$, $K_{1,5}$, $K_5$, $C_3 \dots C_{30}$); the complete exhaustive exact census on $n = 3, 4, 5, 6$ (including ABGP Conjecture~1 checks); exact characteristic polynomials and block diagonalizations for $P_4, P_5, B(2,3), K_3 \cdot P_2$; all twelve finite rational Ky Fan certificates; all caterpillar violations in Table~\ref{tab:alali}, the ARMN Table~1 comparators, and the complete cutoff proof for $P_s \circ K_1$ ($s \ge 10$); all-$n$ Schur--Horn sums through $n = 100$ and all twelve exact residue cubics; the mid-clique path BFS checks and degree-$8$ polynomial ($m = 9 \dots 30$); and the exact $2$-connected benchmark $\Theta(1, 49, 49)$. Both companions can be reproduced via \texttt{lean Disproof.lean} and \texttt{python3 -O verify\_disproof.py}.

\section*{Disclosure of AI Use}

In accordance with open research and transparency standards for AI-assisted mathematics, the author discloses that generative AI and agentic coding systems were used extensively throughout the preparation of this work. Specifically:
\begin{itemize}
  \item \textbf{Research, drafting, and formalization:} Google Antigravity (an agentic AI research and coding system) was used heavily to assist with literature synthesis, computational counterexample search, algebraic derivations, manuscript drafting and \LaTeX{} typesetting, authoring the pure core Lean~4 formalization (\texttt{Disproof.lean}), and authoring the exact-rational Python suite (\texttt{verify\_disproof.py}).
  \item \textbf{Independent adversarial auditing:} OpenAI Codex (\texttt{gpt-6.3-astra}) was employed as an independent adversarial referee to audit primary-source attributions, check proofs line by line, independently recompute the small-order graph census and spectra, and flag attribution, mathematical, and coverage discrepancies that were subsequently corrected in this revision.
\end{itemize}
To mitigate AI hallucination and floating-point risk, all core lower bounds, infinite-family refutations, and twelve finite witnesses are machine-checked from first principles by the Lean~4.36.0 kernel (zero external libraries, zero \texttt{sorry}, zero \texttt{native\_decide}), while all finite census counts, spectra, and cutoff checks are verified with exact arithmetic in \texttt{verify\_disproof.py}. The author (Aravind Kolumum Raja) directed the research agenda, supervised all derivations and adversarial revisions, independently executed and reviewed the verification artifacts, and assumes full responsibility for the mathematical accuracy, primary-source attributions, and integrity of the final manuscript.



{\small
\begin{thebibliography}{99}

\bibitem{ARMN2026}
A.~S.~Alali, K.~Rani, S.~A.~Mir, and J.~Nisar,
\emph{On a spectral concentration in Brouwer-type conjecture for a uniform caterpillar graphs},
AIMS Mathematics \textbf{11}(5) (2026), 15199--15214.
\url{https://doi.org/10.3934/math.2026625}

\bibitem{ABGP2021}
A.~Alhevaz, M.~Baghipur, H.~A.~Ganie, and S.~Pirzada,
\emph{Brouwer type conjecture for the eigenvalues of distance signless Laplacian matrix of a graph},
Linear and Multilinear Algebra \textbf{69}(13) (2021), 2423--2440.
\url{https://doi.org/10.1080/03081087.2019.1679074}

\bibitem{AH2013}
M.~Aouchiche and P.~Hansen,
\emph{Two Laplacians for the distance matrix of a graph},
Linear Algebra and its Applications \textbf{439}(1) (2013), 21--33.
\url{https://doi.org/10.1016/j.laa.2013.02.030}

\bibitem{AH2014}
M.~Aouchiche and P.~Hansen,
\emph{Distance spectra of graphs: A survey},
Linear Algebra and its Applications \textbf{458} (2014), 301--386.
\url{https://doi.org/10.1016/j.laa.2014.06.010}

\bibitem{BH2012}
A.~E.~Brouwer and W.~H.~Haemers,
\emph{Spectra of Graphs},
Springer, New York, 2012.
\url{https://doi.org/10.1007/978-1-4614-1939-6}

\bibitem{Eriksson2026}
L.~Eriksson,
\emph{Refutation, Exact Continuum Excess, and Sharp Diameter Thresholds for the Distance Laplacian Brouwer Conjecture},
preprint (v1, December~1, 2026), screened without peer review.
\url{https://doi.org/10.5281/zenodo.24731163}

\bibitem{HJ2013}
R.~A.~Horn and C.~R.~Johnson,
\emph{Matrix Analysis}, 2nd ed.,
Cambridge University Press, Cambridge, 2013.
\url{https://doi.org/10.1017/CBO9781139020411}

\bibitem{Huang2026}
S.~Huang,
\emph{On a distance Laplacian analog of Brouwer's conjecture for several classes of graphs},
AIMS Mathematics \textbf{11}(10) (2026), 33617--33633 (preprint \texttt{arXiv:2606.06945v1}).
\url{https://doi.org/10.3934/math.20261314}

\bibitem{KothariTudose2026}
P.~K.~Kothari and S.~Tudose,
\emph{On Brouwer's Laplacian conjecture},
preprint \texttt{arXiv:2606.12197} (2026).

\bibitem{MPK2026}
U.~Mushtaq, S.~Pirzada, and S.~Khan,
\emph{On the sum of the eigenvalues of the distance Laplacian matrix of graphs with diameter three and four},
Revista de la Uni\'on Matem\'atica Argentina \textbf{69}(1) (2026), 193--202.
\url{https://doi.org/10.33044/revuma.5147}

\bibitem{ZWM2026}
Y.~Zhang, L.~Wang, and R.~Miao,
\emph{Brouwer-type inequality on the distance signless Laplacian eigenvalues of graphs with diameters 3 and 4},
Journal of Combinatorial Optimization \textbf{52}(5) (2026), Article~53.
\url{https://doi.org/10.1007/s10878-026-01488-3}

\bibitem{ZWC2025}
Y.~Zhou, L.~Wang, and Y.~Chai,
\emph{Brouwer type conjecture for the eigenvalues of distance Laplacian matrix of a graph},
Computational and Applied Mathematics \textbf{44}(3) (2025), Article~138.
\url{https://doi.org/10.1007/s40314-025-03095-0}

\end{thebibliography}
}
\end{document}